\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,textwidth=154mm,textheight=238mm,centering,headheight=14pt,headsep=6mm]{geometry}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}

\hypersetup{
  pdfauthor={Rejnaldo Narkaj},
  pdftitle={Power substitutions, dyadic saturation, and reciprocity obstructions in the Habiro ring}
}
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\D}{\mathcal D}
\newcommand{\Pow}{\mathcal P}
\newcommand{\Pbar}{\overline{\mathcal P}}
\newcommand{\QQ}{\mathcal Q}
\newcommand{\Lcyc}{L_{\mathrm{cyc}}}
\newcommand{\Cring}{\mathcal C_{\Z}}
\newcommand{\mf}{\mathfrak}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\aug}{aug}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Nm}{N}

\allowdisplaybreaks[1]

\title[Power substitutions and reciprocity obstructions]{Power substitutions, dyadic saturation, and reciprocity obstructions in the Habiro ring}
\author{Rejnaldo Narkaj}

\begin{document}

\begin{abstract}
Let $V$ be the group of units of the integral Habiro ring $H$ with value $1$ and derivative $0$ at $1$, let $\Pow=\langle\psi_m\D:m\ge1\rangle$ be the subgroup generated by all positive power substitutions of the lifted cyclotomic block group $\D$, and put $\QQ=V/\Pbar$. Reduction to the cyclic group rings $S_M=\Z[q]/(q^M-1)$ induces a continuous injection $\QQ\hookrightarrow \Lcyc=\varprojlim_M A_M$ into the inverse limit of the finite Hoechsmann quotients $A_M=U(M)/Y_M$. We determine the exact torsion subgroups $\QQ[p]$ whenever nontrivial, obtaining unconditionally $\QQ[3]\simeq\prod_{j\ge0}\Z/3\Z$, and we show that $\QQ\hookrightarrow \Lcyc$ fails to be surjective in a strong way. Using a single logarithmic derivative filtration in characteristic two, we prove without class-number computations that $A_{2^a}\{2\}=0$ for all $a\ge1$ and
\[
 A_{3\cdot 2^a}\{2\}\simeq\bigoplus_{r=0}^{a-4}\Z/2^{a-3-r}\Z \qquad(a\ge4).
\]
We establish a general reciprocity obstruction showing that for every imaginary quadratic field $E$ of fundamental discriminant $-f$, every prime $q_0$ splitting in $E$, and every multiple $m$ of $f$ prime to $q_0$, an explicit logarithmic-derivative functional $\Delta_{f,m,q_0}$ vanishes identically on $H^\times$. Applied to $E=\Q(\sqrt{-2})$ and $q_0=3$ across all $m=2^k$ ($k\ge3$), this excludes the entire $2$-primary group $A_{3\cdot 2^a}\{2\}$ from the image of $H^\times$ and yields a surjection $\Lcyc/\im(H^\times)\twoheadrightarrow\prod_{r\ge0}\Z_2$. The same reciprocity theorem obstructs explicit $p$-adic towers $\Z_3\hookrightarrow \Lcyc$ at orders $7\cdot 3^a$ ($E=\Q(\sqrt{-3})$, $q_0=7$, detected from $M=567$) and $\Z_2\hookrightarrow \Lcyc$ at orders $5\cdot 2^a$ ($E=\Q(i)$, $q_0=5$, detected from $M=1280$).
\end{abstract}

\maketitle

\section{Introduction and main results}\label{sec:intro}

Let $P_n=\prod_{j=1}^n(q^j-1)$, $R_n=\Z[q]/(P_n)$, and let
\[
 H=\varprojlim_n R_n
\]
be the integral Habiro ring \cite{Hab}, equipped with the inverse limit topology of the discrete rings $R_n$. Writing $\pi_n:H\to R_n$ for the canonical projections, the evaluation and logarithmic first derivative at $q=1$ split off the signed monomials $\{\pm q^j:j\in\Z\}$ from $H^\times$, leaving the closed subgroup of normalized units
\[
 V=\{v\in H^\times : v(1)=1,\ v'(1)=0\}.
\]
For each integer $M\ge1$ let $S_M=\Z[q]/(q^M-1)=\Z[C_M]$ be the integral group ring of the cyclic group $C_M=\langle q\rangle$, with continuous reduction $\rho_M:H\to S_M$. The corresponding normalized unit subgroup is
\[
 U(M)=\{u\in S_M^\times : u(1)=1,\ u'(1)\equiv 0\pmod M\}.
\]

For coprime positive integers $a,b$, set $t_{a,b}=(a-1)(b-1)/2$ and consider the normalized cyclotomic block
\[
 B_{a,b}(q)=q^{-t_{a,b}}\frac{(1-q)(1-q^{ab})}{(1-q^a)(1-q^b)}.
\]
Let $D_n^0\subset R_n^\times$ be generated by the blocks $B_{a,b}$ with $(a,b)=1$ and $(ab,n!)=1$, and set $\D=\varprojlim_{n\ge2}D_n^0\subset V$. The positive power substitutions $\psi_j(f)(q)=f(q^j)$ ($j\ge1$) act continuously on $H$ and preserve $V$. Let
\[
 \Pow=\langle \psi_j\D : j\ge1\rangle \le V,\qquad
 \QQ=V/\Pbar,
\]
where $\Pbar$ is the closure of $\Pow$ in $V$. In the companion paper \cite{Dist}, it is proved that $\D\subsetneq\Pow\subsetneq\Pbar\subsetneq V$, that $\rho_M(\Pow)=Y_M$ coincides with Hoechsmann's internal direct product \cite{Hoe}
\[
 Y_M = \prod_{\substack{d\mid M\\ d>2}} W(C_d) \subset U(M),
\]
and that $\Pbar=\{v\in V : \rho_M(v)\in Y_M\ \text{for all }M\ge2\}$. Passing to the finite quotients $A_M=U(M)/Y_M$ and taking the inverse limit over divisibility
\[
 \Lcyc = \varprojlim_M A_M,
\]
we obtain a continuous injective homomorphism
\begin{equation}\label{eq:comparison}
 \iota:\QQ \lhook\joinrel\longrightarrow \Lcyc.
\end{equation}
Moreover, by \cite[Proposition~9.3]{Dist}, $\iota$ induces a topological isomorphism on every finite-exponent torsion subgroup:
\begin{equation}\label{eq:tor-iso}
 \QQ[s] \xrightarrow{\;\sim\;} \Lcyc[s] \qquad (s\ge2).
\end{equation}
Two natural questions arise: what is the structure of the torsion subgroups $\QQ[p]$, and is the comparison map \eqref{eq:comparison} surjective?

\subsection{Main results}
We answer both questions. Throughout, for a finite abelian group $A$ and a prime $p$, we write $A\{p\}$ for its $p$-primary Sylow subgroup. Arbitrary units of $H^\times$ or $S_M^\times$ are projected to $V$ or $U(M)$ by dividing out their signed monomial parts before taking classes in $\QQ$ or $A_M$.

\begin{theorem}[Torsion replication in $\QQ$]\label{thm:torsion}
Let $p$ be a prime. If $\QQ[p]\ne 0$, then there is a topological isomorphism
\[
 \QQ[p] \simeq \prod_{j\ge0}\Z/p\Z.
\]
In particular, $\QQ[3]\simeq\prod_{j\ge0}\Z/3\Z$ unconditionally. Using the index $|A_{65}|=2$ from \cite[Table~2]{FGP}, one also has $\QQ[2]\simeq\prod_{j\ge0}\Z/2\Z$ and $\QQ[6]\simeq\prod_{j\ge0}\Z/6\Z$.
\end{theorem}

At orders divisible by $2$ and $3$, the situation is starkly different from \eqref{eq:tor-iso}: compatible $2$-primary towers exist in $\Lcyc$, yet are completely obstructed from lifting to $H^\times$.

\begin{theorem}[Dyadic saturation and global exclusion at $3\cdot 2^a$]\label{thm:dyadic}
For every $a\ge1$ one has $A_{2^a}\{2\}=0$. For every $a\ge4$ and $N=2^a$, there is an explicit compatible sequence of classes $x_a\in A_{3N}\{2\}$ of order $2^{a-3}$ such that
\[
 A_{3N}\{2\} = \bigoplus_{r=0}^{a-4}\langle \psi_{2^r} x_{a-r}\rangle
 \simeq \bigoplus_{r=0}^{a-4}\Z/2^{a-3-r}\Z.
\]
Every global unit $f\in H^\times$ has trivial $2$-primary projection in $A_{3N}$. Passing to the inverse limit yields a continuous surjection
\[
 \Lcyc/\im(H^\times) \twoheadrightarrow \varprojlim_{a\ge4} A_{3\cdot 2^a}\{2\} \simeq \prod_{r\ge0}\Z_2.
\]
\end{theorem}

Notice that Theorem~\ref{thm:dyadic} requires no class-number calculation (not even the parity of $h_{2^a}^+$) and no finite index tables: both the vanishing of $A_{2^a}\{2\}$ and the vanishing of the relative $2$-primary kernel are derived from a single logarithmic-derivative filtration in characteristic two. At $a=4$ ($M=48$) and $a=5$ ($M=96$), Theorem~\ref{thm:dyadic} gives $A_{48}\{2\}\simeq\Z/2\Z$ and $A_{96}\{2\}\simeq\Z/4\Z\oplus\Z/2\Z$, matching the full orders $|A_{48}|=2$ and $|A_{96}|=8$ computed in \cite{FGP}.

The global exclusion in Theorem~\ref{thm:dyadic} is an instance of a general reciprocity law on $H^\times$. For $f\in H^\times$ and a root of unity $\eta$, let $D_\eta(f)=\eta f'(\eta)/f(\eta)$ be the logarithmic derivative evaluated at $\eta$ (defined using any polynomial representative at a level retaining the first jet at $\eta$).

\begin{theorem}[General reciprocity obstruction]\label{thm:recip}
Let $E=\Q(\sqrt{-D})$ ($D>0$) be an imaginary quadratic field of fundamental discriminant $-f$, with associated odd primitive quadratic character $\chi:(\Z/f\Z)^\times\to\{\pm1\}$. Let $q_0$ be any rational prime that splits in $E$ (that is, $\chi(q_0)=+1$, allowing $q_0=2$), and let $m\ge1$ be any multiple of $f$ with $q_0\nmid m$. Fix primitive roots $\zeta_{q_0}$ and $\zeta_m$, and for $u\in H^\times$ set
\begin{equation}\label{eq:delta-def}
 \Delta_{f,m,q_0}(u)
 = \sum_{b\in(\Z/m\Z)^\times}\chi(b)
   \left(\sum_{j=1}^{q_0-1} D_{\zeta_{q_0}^j\zeta_m^b}(u)
         - (q_0-1)D_{\zeta_m^b}(u)\right)\in\OO_E,
\end{equation}
where $\chi(b)=\chi(b\bmod f)$. Then:
\begin{enumerate}
\item $\Delta_{f,m,q_0}(u)=0$ for every $u\in H^\times$;
\item for every multiple $M$ of $q_0 m$, $\Delta_{f,m,q_0}$ induces a homomorphism $S_M^\times\to\OO_E/M\OO_E$ that vanishes on signed monomials and on $Y_M$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:dyadic} uses Theorem~\ref{thm:recip} for $E=\Q(\sqrt{-2})$ ($f=8$, $q_0=3$) along the entire tower $m=2^k$ ($k\ge3$), yielding a triangular system that kills every $2$-primary coordinate simultaneously. Other split pairs $(E,q_0)$ produce further obstructed $p$-adic towers in $\Lcyc$, including at odd primes $p$.

\begin{theorem}[Obstructed towers at $7\cdot 3^a$ and $5\cdot 2^a$]\label{thm:towers}
\leavevmode
\begin{enumerate}
\item \textup{(A $3$-adic tower via $E=\Q(\sqrt{-3})$, $q_0=7$.)} For each $a\ge2$ there is an explicit class $x_a^{(3)}\in A_{7\cdot 3^a}\{3\}$ with compatible reductions, satisfying $\ord(x_a^{(3)})\ge 3^{a-3}$ for $a\ge4$. These classes extend to a closed embedding $\Z_3\hookrightarrow \Lcyc$ whose nonzero image is disjoint from $\im(H^\times)$, detected by $\Delta_{3,3,7}$ already at level $M=567$ ($a=4$).
\item \textup{(A second $2$-adic tower via $E=\Q(i)$, $q_0=5$.)} For each $a\ge3$ there is an explicit class $x_a^{(2)}\in A_{5\cdot 2^a}\{2\}$ with compatible reductions, satisfying $\ord(x_a^{(2)})\ge 2^{a-5}$ for $a\ge6$. These classes extend to a closed embedding $\Z_2\hookrightarrow \Lcyc$ whose nonzero image is disjoint from $\im(H^\times)$, detected by $\Delta_{4,4,5}$ for all $a\ge8$ ($M\ge1280$).
\end{enumerate}
\end{theorem}

\subsection{Context and organization}
In the recent framework of Habiro cohomology \cite{GSWZ,Wag} and cyclosyntomic regulators \cite{BG}, the finite cyclic quotients $S_M=\Z[q]/(q^M-1)$ are identified with truncated big $q$-Witt rings $q\text{-}W_M(\Z)$, and their inverse limit $\Cring=\varprojlim_M S_M$ is the cyclotomic ring of $\Z$. Bouis and Gazda \cite[Remark~3.19]{BG} show that the additive cyclotomic logarithm on $\Cring$ cannot lift to $H$. The quotient $\Lcyc/\im(H^\times)$ is a multiplicative quotient of $\Cring^\times/\im(H^\times)$: Theorems~\ref{thm:dyadic} and~\ref{thm:towers} show that this multiplicative obstruction already contains $\prod_{r\ge0}\Z_2$ as a quotient and an embedded copy of $\Z_3$, detected systematically by the reciprocity functionals of Theorem~\ref{thm:recip}. For background on integral group-ring units and Hoechsmann's construction, see \cite{Hoe,JdR,FGP}.

Section~\ref{sec:torsion} proves Theorem~\ref{thm:torsion}. Section~\ref{sec:pure} establishes the characteristic-two filtration lemma and proves $A_{2^a}\{2\}=0$. Sections~\ref{sec:relker} and~\ref{sec:image} determine the relative $2$-primary kernel and exact image at orders $3\cdot 2^a$. Section~\ref{sec:recip} proves the general reciprocity law (Theorem~\ref{thm:recip}) in a self-contained way via the ramification jump of the local Kummer extension. Section~\ref{sec:exclusion} completes the proof of Theorem~\ref{thm:dyadic}, and Section~\ref{sec:towers} constructs and obstructs the towers at $7\cdot 3^a$ and $5\cdot 2^a$ (Theorem~\ref{thm:towers}).

\subsection*{Conventions on \texorpdfstring{$Y_M$}{YM}}
We recall from \cite[Proposition~2.5]{Dist} and \cite[Theorems~2.2 and~2.5]{Hoe} the coordinate description of $Y_M$. For $d>2$, put $G_d=(\Z/d\Z)^\times/\{\pm1\}$ and $I_d=\ker(\aug:\Z[G_d]\to\Z)$. The subgroup $Y_M\subset U(M)$ is the internal direct product over all divisors $d\mid M$, $d>2$, of subgroups $W(C_d)\simeq I_d^2$, where $([e]-1)([b]-1)\in I_d^2$ maps to
\[
 B_{e,b}(T)=T^{-(e-1)(b-1)/2}\frac{(1-T)(1-T^{eb})}{(1-T^e)(1-T^b)},\qquad T=q^{M/d},
\]
for coprime odd positive representatives $e,b$ prime to $d$. Substitution by a unit acts on $I_d^2$ by group-ring multiplication, and reduction $S_M\to S_N$ ($N\mid M$) on matching generators acts by residue reduction on $I_d^2$. For $d=2^k$ ($k\ge3$), the class $[3]$ generates the cyclic group $G_d$ of order $s=2^{k-2}$ because $v_2(3^{2^i}-1)=i+2$ for $i\ge1$ and $-1\notin\langle3\rangle\bmod 8$. Writing $\nu_s(X)=\sum_{i=0}^{s-1}X^i$, the map
\[
 \Z[X]/(\nu_s(X)) \xrightarrow{\;\sim\;} I_{2^k}^2,\qquad 1\longmapsto ([3]-1)^2,
\]
is an isomorphism of $\Z[G_{2^k}]$-modules, since $X^s-1=(X-1)\nu_s(X)$ and $\nu_s(1)=s\ne0$. In $\Q\otimes S_{2^k}$, the generator corresponding to $([3]-1)^2$ is represented by the single rational function
\begin{equation}\label{eq:w-def}
 w(X)=X^{-2}\frac{1+X^3+X^6}{1+X+X^2}
 =X^{-2}\frac{(1-X)(1-X^9)}{(1-X^3)^2},
\end{equation}
which equals $B_{3,3+2^k}(X)$ at every $2^k$-th root of unity, including $1$.

\section{Torsion replication in the Habiro unit quotient}\label{sec:torsion}

Recall from \cite[Section~9]{Dist} that $\QQ=\varprojlim_n G_n$ topologically, where $G_n=R_n^\times/\pi_n(\{\pm q^j\}\Pow)$ is a finitely generated abelian group for every $n\ge2$. Consequently, for every $s\ge2$, $\QQ[s]=\varprojlim_n G_n[s]$ is a compact, second-countable, totally disconnected abelian group, and the comparison isomorphism \eqref{eq:tor-iso} is a homeomorphism.

\begin{lemma}\label{lem:sub-inj}
For all positive integers $M,r\ge1$, the substitution $\psi_r:S_M\to S_{rM}$ ($q\mapsto q^r$) induces an injective homomorphism $\psi_r:A_M\hookrightarrow A_{rM}$.
\end{lemma}

\begin{proof}
Since $q\mapsto q^r$ preserves augmentation and multiplies the derivative at $1$ by $r$, it carries $U(M)$ into $U(rM)$. On $Y_M=\prod_{d\mid M,\,d>2}W(C_d)$, $\psi_r$ identifies $Y_M$ with the subproduct of $Y_{rM}$ indexed by the same subgroup orders $d\mid M$ (whose generators are $q^{rM/d}=(q^r)^{M/d}$). Suppose $u\in U(M)$ satisfies $\psi_r(u)\in Y_{rM}$. Since $A_M$ is finite, some positive power $u^e$ belongs to $Y_M$, so $\psi_r(u)^e$ lies in the subproduct $\psi_r(Y_M)$. Because $Y_{rM}$ is the internal direct product of $\psi_r(Y_M)$ and the complementary factors $W(C_{d'})$ ($d'\mid rM$, $d'\nmid M$), and each $W(C_{d'})\simeq I_{d'}^2$ is torsion-free, the complementary coordinates of $\psi_r(u)$ vanish. Thus $\psi_r(u)\in\psi_r(Y_M)$. As $\psi_r:S_M\to S_{rM}$ is injective on the $\Z$-basis $\{1,q,\dots,q^{M-1}\}$, it follows that $u\in Y_M$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:torsion}]
Let $p$ be a prime and assume $\QQ[p]\ne0$. Since $\QQ[p]=\varprojlim_n G_n[p]$ is a compact metrizable abelian group of exponent $p$, each finite image $H_n=\im(\QQ[p]\to G_n[p])$ is a finite $\F_p$-vector space, and the transition surjections $H_{n+1}\twoheadrightarrow H_n$ split over $\F_p$. Choosing compatible splittings yields a topological isomorphism $\QQ[p]\simeq\prod_{j\in I}\Z/p\Z$ for a countable index set $I$. It therefore suffices to show that $\QQ[p]$ is infinite.

Choose $0\ne x\in\QQ[p]$. By \eqref{eq:comparison}, there exists $M\ge2$ such that $x_M:=\rho_M(x)\ne0$ in $A_M[p]$. Consider the elements $\psi_{M^i}(x)\in\QQ[p]$ for $i\ge0$. We claim that they are linearly independent over $\F_p$. Suppose there is a nontrivial relation $\sum_{i=0}^k c_i\psi_{M^i}(x)=0$ in $\QQ[p]$ with $c_i\in\F_p$, and let $i_0$ be the least index with $c_{i_0}\ne0$. Project to $A_{M^{i_0+1}}$. For every $i>i_0$, the reduction $\rho_{M^{i_0+1}}(\psi_{M^i}(x))$ factors through $\rho_1(x)=0$ because $M^{i_0+1}\mid M^i$. Hence
\[
 0 = \rho_{M^{i_0+1}}\!\left(\sum_{i=0}^k c_i\psi_{M^i}(x)\right)
   = c_{i_0}\,\psi_{M^{i_0}}(x_M) \quad\text{in }A_{M^{i_0+1}}.
\]
By Lemma~\ref{lem:sub-inj} with $r=M^{i_0}$, $\psi_{M^{i_0}}(x_M)$ has order $p$ in $A_{M^{i_0+1}}$, contradicting $c_{i_0}\not\equiv0\pmod p$. Thus $\QQ[p]$ is infinite, proving $\QQ[p]\simeq\prod_{j\ge0}\Z/p\Z$.

For $p=3$, \cite[Theorem~1.2]{Dist} constructs explicitly without index tables a unit $v_0\in V$ with $v_0^3\in\Pbar$ and $\rho_{74}(v_0)\notin Y_{74}$, giving $0\ne [v_0]\in\QQ[3]$ and hence $\QQ[3]\simeq\prod_{j\ge0}\Z/3\Z$.

For $p=2$, \cite[Table~2]{FGP} gives $|A_{65}|=2$ (since the Hoechsmann generators of \cite[\S4]{FGP} agree with the $B_{a,b}$ up to signed monomials). Take the unique nonzero class $y\in A_{65}[2]$. Since $\gcd(2,65)=1$, the transfer homomorphism of \cite[Lemma~9.1]{Dist} and the Chinese remainder sections of \cite[Section~9.2]{Dist} extend $y$ to an element of $\Lcyc[2]$, which lifts to a nonzero element of $\QQ[2]$ by \eqref{eq:tor-iso}. Therefore $\QQ[2]\simeq\prod_{j\ge0}\Z/2\Z$, and $\QQ[6]=\QQ[2]\times\QQ[3]\simeq\prod_{j\ge0}\Z/6\Z$.
\end{proof}

\section{Characteristic-two filtration and pure dyadic saturation}\label{sec:pure}

We now establish the characteristic-two independence lemma that drives both the pure dyadic theorem and the relative kernel theorem.

\begin{lemma}\label{lem:char2-indep}
Let $N=2^a\ge4$ and put $h(X)=X/(1+X+X^2)\in\F_2[X]/(X^N-1)$. Then the $s=N/4$ elements $h(X^j)$, for odd $j$ with $1\le j<N/2$, are linearly independent over $\F_2$.
\end{lemma}

\begin{proof}
Since $3\nmid N$, the polynomial $1+X+X^2$ is coprime to $X^N-1$ over $\F_2$, so $h(X)$ is well defined and satisfies $h(X^{-1})=h(X)$. For $N=4$ ($s=1$) we have $h(X)\ne0$, so assume $N\ge8$.

Set $u=X+1$ and $y=X+X^{-1}=u^2/(1+u)$ in $\F_2[X]/(X^N-1)=\F_2[u]/(u^N)$. Then $y^{2s}=u^N/(1+u)^{N/2}=0$, while $1,y,\dots,y^{2s-1}$ have distinct $u$-valuations $0,2,\dots,N-2<N$ and are therefore linearly independent over $\F_2$. Moreover,
\[
 h(X)=\frac{1}{1+y}=\sum_{k=0}^{2s-1} y^k \in \F_2[y]/(y^{2s}).
\]
The group $G_N=(\Z/N\Z)^\times/\{\pm1\}$ is cyclic of order $s$, generated by $T=[3]$, so $\{1,T-1,\dots,(T-1)^{s-1}\}$ is an $\F_2$-basis of $\F_2[G_N]$. It suffices to show that the elements $(T-1)^m h$ ($0\le m\le s-1$) have strictly increasing $y$-valuations in $\F_2[y]/(y^{2s})$.

In characteristic two we have $T(y)=X^3+X^{-3}=y+y^3$. Hence for every integer $j\ge0$,
\begin{align*}
 (T-1)(y^{2j+1}) &= y^{2j+1}\bigl((1+y^2)^{2j+1}+1\bigr) \equiv y^{2j+3} \pmod{y^{2j+5}},\\
 (T-1)(y^{2j})   &= y^{2j}\bigl((1+y^4)^j+1\bigr) \in y^{2j+4}\F_2[y].
\end{align*}
In particular, $(T-1)(1)=0$, $(T-1)(y)=y^3$, $(T-1)(y^2)=y^6$, and $(T-1)(y^k)\in y^{k+2}\F_2[y]$ for all $k\ge1$. Applying $T-1$ to $h=\sum_{k=0}^{2s-1}y^k$ gives $v_y((T-1)h)=3$. If $f\in\F_2[y]/(y^{2s})$ has odd $y$-valuation $v_y(f)=2j+1<2s-1$, then the leading term $y^{2j+1}$ maps to $y^{2j+3}+O(y^{2j+5})$, the next term $y^{2j+2}$ maps into $y^{2j+6}\F_2[y]$, and all terms of degree $\ge 2j+3$ map into $y^{2j+5}\F_2[y]$. Thus $v_y((T-1)f)=2j+3$. By induction,
\[
 v_y\bigl((T-1)^m h\bigr) = 2m+1 \qquad (1\le m\le s-1),
\]
together with $v_y(h)=0$. Since $2s-1<2s$, these $s$ valuations are distinct and below $2s$, proving linear independence.
\end{proof}

We also record the elementary classification of square roots of unity in $S_N[\omega]$, where $\omega=\zeta_3$.

\begin{lemma}\label{lem:sqroots}
Let $N=2^a\ge2$ and set $D_N=S_N[\omega]=\Z[\omega][X]/(X^N-1)$.
\begin{enumerate}
\item Every $\eta\in D_N$ with $\eta^2=1$ belongs to $\{\pm1,\pm X^{N/2}\}$.
\item If $v\in D_N^\times$ satisfies $v(-X)/v(X)\in\{\pm1,\pm X^{N/2}\}$, then $v(-X)/v(X)=\pm1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\eta=\sum_{i=0}^{N-1} c_i X^i$ with $c_i\in\Z[\omega]$. At every $N$-th root of unity $t$, $\eta(t)=\pm1$ has modulus $1$. By Parseval's identity, $\sum_{i=0}^{N-1}|c_i|^2=1$. Since every nonzero element of $\Z[\omega]$ has modulus at least $1$, exactly one coefficient is nonzero, so $\eta=\zeta X^j$ with $\zeta\in\Z[\omega]^\times$ and $0\le j<N$. Now $\eta^2=\zeta^2 X^{2j}=1$ forces $\zeta^2=1$ (hence $\zeta=\pm1$) and $2j\equiv0\pmod N$ (hence $j\in\{0,N/2\}$), proving (1).

For (2), suppose $v(-X)=\pm X^{N/2}v(X)$ for $v=\sum_{i=0}^{N-1} a_i X^i\in D_N^\times$. Comparing coefficients of $X^i$ and $X^{i+N/2}$ gives $(-1)^i a_i = \pm a_{i+N/2}$ for $0\le i<N/2$. Consequently $a_i+a_{i+N/2}\in 2\Z[\omega]$ for every $i$, so $v(1)=\sum_{i=0}^{N/2-1}(a_i+a_{i+N/2})\in 2\Z[\omega]$, contradicting the invertibility of $v$ in $D_N$.
\end{proof}

\begin{theorem}[Pure dyadic saturation]\label{thm:P1}
For every $a\ge1$, the finite group $A_{2^a}$ has odd order; that is, $A_{2^a}\{2\}=0$.
\end{theorem}

\begin{proof}
Every $z\in U(N)$ is symmetric ($z(X^{-1})=z(X)$): the ratio $z(X)/z(X^{-1})$ has modulus $1$ at every $N$-th root of unity, so equals $\pm X^j$ by Parseval, and the conditions $z(1)=1$ and $z'(1)\equiv0\pmod N$ force $\pm X^j=1$. For $N=2,4$, every root value of $z\in U(N)$ is $\pm1$, so symmetry and normalization give $U(2)=U(4)=1$ and $A_2=A_4=0$.

Assume $N=2^a\ge8$ and that $A_{N/2}\{2\}=0$. Let $z\in U(N)$ satisfy $z^2\in Y_N$. Write
\[
 z^2 = y_{\mathrm{low}}\cdot \prod_{i=0}^{s-2} w(X^{3^i})^{e_i},
\]
where $s=N/4$, $e_i\in\Z$, $w$ is given by \eqref{eq:w-def}, and $y_{\mathrm{low}}\in\prod_{d\mid (N/2),\,d>2} W(C_d)$ is a product of lower blocks (each of which is a function of $X^2$). Since $2\mid N$, the logarithmic derivative $f\mapsto X f'(X)/f(X)$ is a well-defined homomorphism $S_N^\times\to\F_2[X]/(X^N-1)$ that annihilates squares and all functions of $X^2$. Applying it to $z^2$ kills both $z^2$ and $y_{\mathrm{low}}$. On the top generator $w(X)=X^{-2}(1+X^3+X^6)/(1+X+X^2)$, direct differentiation in characteristic two gives
\[
 \frac{X w'(X)}{w(X)}
 = \frac{X^3}{1+X^3+X^6}+\frac{X}{1+X+X^2}
 = h(X)+h(X^3),
\]
where $h(X)=X/(1+X+X^2)$. Hence
\[
 0 = \sum_{i=0}^{s-2} e_i\bigl(h(X^{3^i})+h(X^{3^{i+1}})\bigr)
   \quad\text{in }\F_2[X]/(X^N-1).
\]
Since $\{h(X^{3^i}):0\le i\le s-1\}$ is linearly independent over $\F_2$ by Lemma~\ref{lem:char2-indep}, the consecutive sums $h(X^{3^i})+h(X^{3^{i+1}})$ ($0\le i\le s-2$) are also linearly independent over $\F_2$. Thus every $e_i$ is even.

Dividing $z$ by $\prod_{i=0}^{s-2} w(X^{3^i})^{e_i/2}\in W(C_N)\subset Y_N$, we obtain $v\in U(N)$ such that $v^2=y_{\mathrm{low}}$ is a function of $X^2$. Therefore $(v(-X)/v(X))^2=1$ in $S_N\subset D_N$. By Lemma~\ref{lem:sqroots}(2), $v(-X)/v(X)=\pm1$. Since $v$ is symmetric and $4\mid N$, pairing $X^j$ with $X^{N-j}$ for odd $j$ shows that $v(-1)\equiv v(1)=1\pmod 4$, hence $v(-1)=1$. Evaluating $v(-X)/v(X)=\pm1$ at $X=1$ forces $v(-X)=v(X)$. Thus both $v$ and $v^{-1}$ are polynomials in $X^2$, so $v=\psi_2(v_0)$ for a unique $v_0\in S_{N/2}^\times$. Clearly $v_0(1)=1$, and $2v_0'(1)=v'(1)\equiv0\pmod N$ gives $v_0'(1)\equiv0\pmod{N/2}$, so $v_0\in U(N/2)$. Since $\psi_2(v_0^2)=v^2\in \psi_2(Y_{N/2})$, Lemma~\ref{lem:sub-inj} yields $v_0^2\in Y_{N/2}$. By induction $v_0\in Y_{N/2}$, whence $v=\psi_2(v_0)\in Y_N$ and $z\in Y_N$. Thus $A_N[2]=0$, completing the induction.
\end{proof}

\section{The relative \texorpdfstring{$2$}{2}-primary kernel at \texorpdfstring{$3\cdot 2^a$}{3*2^a}}\label{sec:relker}

Fix $a\ge2$ and put $N=2^a$, $\omega=\zeta_3$, $\lambda=1-\omega\in\Z[\omega]$, and $D_N=S_N[\omega]$. Since $\Phi_3(X^N)=X^{2N}+X^N+1$ reduces to $3$ modulo $X^N-1$ and the two monic polynomials are coprime over $\Q$, the map $q\mapsto(X,\omega X)$ yields a Cartesian square of rings
\begin{equation}\label{eq:pullback}
 S_{3N} \xrightarrow{\;\sim\;} S_N \times_{S_N/3} D_N,
\end{equation}
where $D_N\to S_N/3$ reduces modulo $\lambda$ (sending $\omega\mapsto1$). Let $\tau$ denote the automorphism of $D_N$ fixing $X$ and sending $\omega\mapsto\omega^{-1}$, and let $\sigma$ denote the substitution $X\mapsto X^3$ on $S_N$. Define the homomorphism
\[
 R:S_{3N}^\times \longrightarrow S_N^\times,\qquad R(B,C)=\frac{C\,\tau(C)}{B^2}.
\]
Its image lies in $S_N^\times$ because $C\tau(C)$ is $\tau$-invariant and $\{1,\omega\}$ is a $\Z$-basis of $\Z[\omega]$. If $u=(B,C)\in U(3N)$, then symmetry $u(q^{-1})=u(q)$ reads $B(X^{-1})=B(X)$ and $C(X^{-1})=\tau(C)(X)$; moreover $u(1)=1$ gives $B(1)=1$ and $C(1)\tau(C(1))=u(\omega)u(\omega^{-1})=1$ (as $u(\omega)\in\Z[\omega]^\times$ is real and $\equiv1\pmod\lambda$), while $3N\mid u'(1)$ gives $N\mid R(u)'(1)$. Hence $R$ maps $U(3N)$ into $U(N)$.

Pure dyadic blocks $W(C_{2^k})$ ($k\ge3$) embed in $S_{3N}$ via $q\mapsto q^{3\cdot 2^{a-k}}$ and map diagonally to $(B,B)$ under \eqref{eq:pullback}, so $R$ kills them. For a mixed block $B_{e,b}(q^{2^{a-k}})\in W(C_{3\cdot 2^k})$ ($k\ge2$), the three twists $\omega^j X^{2^{a-k}}$ ($j=0,1,2$) multiply to $B_{e,b}(X^{3\cdot 2^{a-k}})$ by the block distribution identity \cite[(3.1)]{Dist}. Consequently
\[
 R\bigl(B_{e,b}(q^{2^{a-k}})\bigr)
 = \frac{B_{e,b}(X^{3\cdot 2^{a-k}})}{B_{e,b}(X^{2^{a-k}})^3}
 = (\sigma-3)\,B_{e,b}(X^{2^{a-k}}),
\]
writing $(\sigma-3)f=\sigma(f)/f^3$ in multiplicative notation. Since $G_{3\cdot 2^k}\twoheadrightarrow G_{2^k}$ induces a surjection $I_{3\cdot 2^k}^2\twoheadrightarrow I_{2^k}^2$, we obtain $R(Y_{3N})=(\sigma-3)Y_N$, and therefore $R$ induces a homomorphism
\begin{equation}\label{eq:Rbar}
 \bar R : A_{3N} \longrightarrow U(N)/(\sigma-3)Y_N.
\end{equation}

For every integer $j$, define
\[
 r_j = \omega^{-1}\frac{1-\omega X^j}{1-\omega^{-1}X^j}\in D_N^\times.
\]
Explicitly, since $3\nmid N$, expanding $(1-\omega^{-1}X^j)^{-1}=(1-\omega^{-N})^{-1}\sum_{t=0}^{N-1}\omega^{-t}X^{jt}$ gives an integral element of $D_N$, with inverse $\tau(r_j)=r_{-j}=r_j^{-1}$. Note that $r_j\equiv -1\pmod\lambda$ at any $N$-th root $t$ in characteristic three with $t^j=1$, and $r_j\equiv 1\pmod\lambda$ when $t^j\ne1$: indeed, lifting to the same order, $\frac{1-\omega t^j}{1-\omega^{-1}t^j}$ equals $\frac{1-\omega}{1-\omega^{-1}}=-\omega$ at $t^j=1$ and reduces to $1$ otherwise.

\begin{lemma}\label{lem:relker-Y}
For $N=2^a\ge4$, the elements of $Y_{3N}$ with first component $1$ and $R=1$ are precisely
\[
 \left(1,\prod_{1\le j<N/2} r_j^{c_j}\right), \qquad
 \sum_{\substack{1\le j<N/2\\ v_2(j)=d}} c_j \equiv 0 \pmod 2
 \quad (0\le d\le a-2).
\]
\end{lemma}

\begin{proof}
Since $\sigma$ has finite order on the free abelian group $Y_N$, the operator $\sigma-3$ is injective on $Y_N$. Thus an element of $Y_{3N}$ with first component $1$ and $R=1$ has trivial pure-dyadic part, and its mixed component in $W(C_{3\cdot 2^k})$ ($2\le k\le a$) lies in $\ker(I_{3\cdot 2^k}^2\to I_{2^k}^2)$ for each $k$ separately.

Fix $2\le k\le a$ and put $l=2^{a-k}$. Choosing representatives congruent to $1\bmod 3$ identifies $G_{3\cdot 2^k}=(\Z/3\cdot 2^k\Z)^\times/\{\pm1\}$ with $(\Z/2^k\Z)^\times$, under which $\ker(G_{3\cdot 2^k}\to G_{2^k})$ is generated by the involution $\tau_k\equiv -1\pmod{2^k}$ (which acts as $\tau$ on $\omega$ and fixes $X^l$). The kernel of $\Z[G_{3\cdot 2^k}]\to\Z[G_{2^k}]$ consists of elements $(\tau_k-1)\sum_g n_g[g]$, summed over representatives $g$ of $G_{2^k}$. Under the isomorphism $I_{3\cdot 2^k}/I_{3\cdot 2^k}^2\simeq G_{3\cdot 2^k}$ sending $[h]-1\mapsto h$, this element maps to $\tau_k^{\sum n_g}$, so it belongs to $I_{3\cdot 2^k}^2$ if and only if $\sum_g n_g$ is even. Hence $\ker(I_{3\cdot 2^k}^2\to I_{2^k}^2)$ is generated by $(\tau_k-1)^2$ and $(\tau_k-1)([g]-1)$ as $g$ varies over odd residues modulo $2^k$.

Take odd coprime integers $e,b$ with $e\equiv1\pmod{2^k}$, $e\equiv-1\pmod 3$, and $b\equiv g\pmod{2^k}$, $b\equiv1\pmod 3$. Then $2^k\mid (e-1)$, $2\mid (b-1)$, and $3\mid (b-1)$, so the normalizing exponent $t_{e,b}=(e-1)(b-1)/2$ is divisible by $3\cdot 2^k$. At $q^l$, the second component is $\omega^\epsilon X^l$ with $\epsilon\in\{\pm1\}$, $\epsilon\equiv l\pmod 3$. Direct evaluation yields
\[
 B_{e,b}(\omega^\epsilon X^l)
 = \frac{1-\omega^\epsilon X^l}{1-\omega^{-\epsilon}X^l}
   \cdot\frac{1-\omega^{-\epsilon}X^{lb}}{1-\omega^\epsilon X^{lb}}
 = (r_l/r_{lb})^\epsilon.
\]
Taking instead $b\equiv1\pmod{2^k}$ and $b\equiv-1\pmod 3$ gives $2^k\mid t_{e,b}$ and $t_{e,b}\equiv 2\pmod 3$, so $(\omega^\epsilon X^l)^{-t_{e,b}}=\omega^{-2\epsilon}$ and
\[
 B_{e,b}(\omega^\epsilon X^l)
 = \omega^{-2\epsilon}\left(\frac{1-\omega^\epsilon X^l}{1-\omega^{-\epsilon}X^l}\right)^2
 = \omega^{-2\epsilon}(\omega^\epsilon r_l^\epsilon)^2 = r_l^{2\epsilon}.
\]
Since $r_{-j}=r_j^{-1}$, as $g$ runs over odd residues modulo $2^k$, these elements generate precisely the even-sum lattice on the indices $j$ with $v_2(j)=a-k$. Summing over $2\le k\le a$ (so $0\le d=a-k\le a-2$) proves the lemma.
\end{proof}

\begin{lemma}\label{lem:relker-sat}
Let $N=2^a\ge4$ and let $z\in D_N^\times$ satisfy $z^2=\prod_{1\le j<N/2} r_j^{c_j}$. Suppose that the reduction of $z$ modulo $\lambda$ depends only on the order of the $N$-th root of unity at which it is evaluated. Then every $c_j$ is even.
\end{lemma}

\begin{proof}
We proceed by induction on $a\ge2$. Apply the logarithmic derivative $f\mapsto X f'(X)/f(X)$ modulo $2$ to $z^2$. Since $r_j=\omega^{-1}(1-\omega X^j)/(1-\omega^{-1}X^j)$, direct differentiation in $\F_4[X]/(X^N-1)$ gives
\[
 \frac{X r_j'(X)}{r_j(X)}
 = j\left(\frac{\omega X^j}{1+\omega X^j}+\frac{\omega^2 X^j}{1+\omega^2 X^j}\right)
 = j\,\frac{X^j}{1+X^j+X^{2j}} = j\,h(X^j).
\]
Thus all even $j$ vanish and
\[
 0 = \sum_{\substack{1\le j<N/2\\ j\text{ odd}}} (c_j\bmod 2)\,h(X^j)
   \quad\text{in }\F_4[X]/(X^N-1).
\]
By Lemma~\ref{lem:char2-indep} (which persists after extending scalars from $\F_2$ to $\F_4$), $c_j$ is even for every odd $j$. This completes the base case $N=4$.

Assume $N\ge8$ and divide $z$ by $\prod_{j\text{ odd}} r_j^{c_j/2}\in D_N^\times$. Because each $r_j$ reduces modulo $\lambda$ to a function of root order alone, the quotient $v\in D_N^\times$ retains the hypothesis and satisfies $v^2=\prod_{j\text{ even}} r_j^{c_j}$, a polynomial in $X^2$. Hence $(v(-X)/v(X))^2=1$ in $D_N$, so $v(-X)/v(X)=\pm1$ by Lemma~\ref{lem:sqroots}(2). At a primitive fourth root of unity $t$ in characteristic three, $-t$ also has order $4$, so the root-order hypothesis forces $v(-t)\equiv v(t)\pmod\lambda$. Since $1\not\equiv-1\pmod\lambda$, we must have $v(-X)=v(X)$ integrally in $D_N$.

Thus $v(X)=v_0(X^2)$ for a unique $v_0\in D_{N/2}^\times$ with $v_0^2=\prod_{1\le j'<N/4} r_{j'}^{c_{2j'}}$. For any root $t_0$ of order $2^m>1$ dividing $N/2$, all square roots of $t_0$ have order $2^{m+1}$, while at $t_0=1$ the value $v_0(1)=v(1)$ is unique; hence $v_0\bmod\lambda$ again depends only on the root order. By induction every $c_{2j'}$ is even.
\end{proof}

\begin{theorem}[Vanishing of the relative $2$-primary kernel]\label{thm:P4}
For every $a\ge2$ and $N=2^a$, $\ker(\bar R)\{2\}=0$.
\end{theorem}

\begin{proof}
It suffices to show $\ker(\bar R)[2]=0$. Take $u\in U(3N)$ with $u^2\in Y_{3N}$ and $R(u)\in(\sigma-3)Y_N$. Since $R(Y_{3N})=(\sigma-3)Y_N$, dividing $u$ by an element of $Y_{3N}$ arranges $R(u)=1$. Writing $u=(B,C)$ in \eqref{eq:pullback}, we have $B\in U(N)$ and $B^2\in Y_N$ (as $u^2\in Y_{3N}$ projects to $B^2$ in $S_N$). By Theorem~\ref{thm:P1}, $B\in Y_N$. Dividing $u$ by the diagonal lift $(B,B)\in Y_{3N}$ (realized via $X\mapsto q^e$ with $e\equiv1\pmod N$, $3\mid e$), we reduce to $u=(1,z)\in U(3N)$ with $z\in D_N^\times$, $z\equiv1\pmod\lambda$, $R(u)=1$, and $u^2\in Y_{3N}$.

By Lemma~\ref{lem:relker-Y}, $z^2=\prod_{1\le j<N/2} r_j^{c_j}$ with $\sum_{v_2(j)=d}c_j$ even for all $0\le d\le a-2$. Since $z\equiv1\pmod\lambda$, Lemma~\ref{lem:relker-sat} implies that every $c_j$ is even, so
\[
 z = \eta \prod_{1\le j<N/2} r_j^{c_j/2}
\]
for some $\eta\in D_N$ with $\eta^2=1$. By Lemma~\ref{lem:sqroots}(1), $\eta\in\{\pm1,\pm X^{N/2}\}$. We determine $\eta$ by reducing modulo $\lambda$: at every root $t$ of exact order $N/2$ or $N$ in characteristic three, we have $t^j\ne1$ for all $1\le j<N/2$, so every $r_j(t)\equiv1\pmod\lambda$, while $z(t)\equiv1\pmod\lambda$. Hence $\eta(t)\equiv1\pmod\lambda$ both at order $N/2$ (where $t^{N/2}=1$) and at order $N$ (where $t^{N/2}=-1$). Since $1\not\equiv-1\pmod\lambda$, these two evaluations distinguish the four elements of $\{\pm1,\pm X^{N/2}\}$ and force $\eta=1$.

Finally, evaluating $1\equiv z(t)\equiv\prod_{1\le j<N/2} r_j(t)^{c_j/2}\pmod\lambda$ at a primitive root $t$ of order $2^m$ ($0\le m\le a-2$) yields
\[
 \sum_{\substack{1\le j<N/2\\ 2^m\mid j}} \frac{c_j}{2} \equiv 0 \pmod 2
 \qquad (0\le m\le a-2),
\]
because $r_j(t)\equiv-1\pmod\lambda$ if $2^m\mid j$ and $1$ otherwise. Taking successive differences between $m=d$ and $m=d+1$ gives $\sum_{v_2(j)=d} c_j/2\equiv 0\pmod 2$ for every $0\le d\le a-2$. By Lemma~\ref{lem:relker-Y}, $u=(1,z)\in Y_{3N}$.
\end{proof}

\section{Exact \texorpdfstring{$2$}{2}-primary image at \texorpdfstring{$3\cdot 2^a$}{3*2^a}}\label{sec:image}

Fix $a\ge4$ and $N=2^a$. By Theorem~\ref{thm:P1}, the $2$-primary part of the target of \eqref{eq:Rbar} is
\[
 \bigl(U(N)/(\sigma-3)Y_N\bigr)\{2\}
 = \bigl(Y_N/(\sigma-3)Y_N\bigr)\{2\}
 = \prod_{k=3}^a \bigl(W(C_{2^k})/(\sigma-3)W(C_{2^k})\bigr)\{2\}.
\]
Under the isomorphism $\Z[X]/(\nu_s(X))\simeq I_{2^k}^2$ ($s=2^{k-2}$) of Section~\ref{sec:intro}, quotienting by $\sigma-3=X-3$ evaluates at $X=3$, yielding $\Z/\nu_s(3)\Z$ where $\nu_s(3)=(3^s-1)/2$. Since $v_2(3^{2^{k-2}}-1)=k$, we have $v_2(\nu_s(3))=k-1$. Indexing the factor $W(C_{2^{a-r}})$ (embedded via $q\mapsto q^{2^r}$, generator $w(X^{2^r})$) by $r=0,1,\dots,a-3$, we obtain an identification
\begin{equation}\label{eq:Qa-coords}
 \bigl(U(N)/(\sigma-3)Y_N\bigr)\{2\} \simeq \prod_{r=0}^{a-3}\Z/2^{a-r-1}\Z,
\end{equation}
sending an element $\prod_{r=0}^{a-3} w(X^{2^r})^{P_r(\sigma)}\in Y_N$ to the tuple $(c_r)_{r=0}^{a-3}$ with $c_r=P_r(3)\bmod 2^{a-r-1}$.

\begin{proposition}\label{prop:P2}
For every $a\ge4$ and $N=2^a$, the image of $\bar R:A_{3N}\{2\}\to \prod_{r=0}^{a-3}\Z/2^{a-r-1}\Z$ consists precisely of the tuples
\begin{equation}\label{eq:param}
 c_r = 4y_r - 2y_{r-1} \qquad (0\le r\le a-3),
\end{equation}
with $y_{-1}=y_{a-3}=0$ and arbitrary $y_r\in\Z/2^{a-3-r}\Z$ for $0\le r\le a-4$. It is generated by the images of the compatible classes $\psi_{2^r}(x_{a-r})$ ($0\le r\le a-4$) constructed below.
\end{proposition}

\begin{proof}
On $S_N/3=\F_3[X]/(X^N-1)$, the substitution $\sigma(X)=X^3$ coincides with the $3$-Frobenius endomorphism, so $(\sigma-3)(y)=y^3/y^3=1$ identically on $(S_N/3)^\times$. Hence reduction modulo $3$ factors through $Y_N/(\sigma-3)Y_N\to(S_N/3)^\times$. For any $u=(B,C)\in U(3N)$, the gluing condition $C\equiv B\pmod\lambda$ implies $R(u)=C\tau(C)/B^2\equiv 1\pmod 3$. Thus $\im(\bar R)\{2\}$ lies inside the kernel of reduction modulo $3$ on \eqref{eq:Qa-coords}.

Because $X^N-1$ is separable over $\F_3$, a unit of $S_N/3$ equals $1$ if and only if it evaluates to $1$ at every primitive $2^m$-th root of unity $t$ in $\overline{\F}_3$ ($0\le m\le a$). In characteristic three, for $t\ne1$, \eqref{eq:w-def} reduces to $w(t)=(t+t^{-1}-2)^2$:
\begin{itemize}
\item for $m\le2$ ($t^4=1$), $w(t)=1$ (using augmentation at $t=1$);
\item for $m=3$ ($t^4=-1$), $(t+t^{-1})^2=-1$ gives $w(t)=-(t+t^{-1})$, which has order $4$ in $\F_9^\times$ (whose $2$-Sylow has order $8$);
\item for $m\ge4$, set $p_m=3^{2^{m-3}}$. Since $v_2(p_m-1)=m-1$, we have $t^{p_m}=-t$, and the block distribution identity yields $w(t^2)=w(t)w(-t)=w(t)^{1+p_m}$.
\end{itemize}
By induction on $m\ge3$, the $2$-part of the order of $w(t)$ in $\F_3(t)^\times$ is exactly $2^{m-1}$, since $v_2(1+p_m)=1$. For $0\le r\le m-3$, iterating $w(t^2)=w(t)^{1+p_m}$ shows that
\[
 w(t^{2^r}) = w(t)^{E_{m,r}}, \qquad
 E_{m,r} = \prod_{i=m-r+1}^m (1+p_i).
\]
Because $p_i\equiv1\pmod{2^{i-1}}$, we have $1+p_i\equiv2\pmod{2^{i-1}}$. Replacing any single factor $1+p_i$ by $2$ changes the product by a multiple of $2^{(i-1)+(r-1)}\ge 2^{m-1}$ (as $i\ge m-r+1$). Hence $E_{m,r}\equiv 2^r\pmod{2^{m-1}}$. Since $w(t)$ has $2$-part order $2^{m-1}$ and $w(t^{2^r})=1$ for $r>m-3$, the vanishing of the $2$-part at order $2^m$ is equivalent to
\[
 \sum_{r=0}^{m-3} 2^r c_r \equiv 0 \pmod{2^{m-1}} \qquad (3\le m\le a).
\]
Solving sequentially from $m=3$ to $m=a$: at $m=3$, $c_0\equiv0\pmod 4$, so $c_0=4y_0$ with $y_0\in\Z/2^{a-3}\Z$. Inductively, substituting $c_j=4y_j-2y_{j-1}$ for $0\le j<r$ telescopes the partial sum at $m=r+3$ to $2^{r+1}y_{r-1}+2^r c_r\equiv 0\pmod{2^{r+2}}$, forcing $4\mid(c_r+2y_{r-1})$ and hence $c_r=4y_r-2y_{r-1}$ with $y_r\in\Z/2^{a-3-r}\Z$. At the final row $m=a$ ($r=a-3$), the congruence $c_{a-3}\equiv -2y_{a-4}\pmod 4$ fixes $c_{a-3}$ uniquely in $\Z/4\Z$, so $y_{a-3}=0$. This establishes the parametrization \eqref{eq:param} for the entire kernel of reduction modulo $3$.

It remains to realize the basis vectors $y_r=1$ (all other $y_j=0$) in $\im(\bar R)\{2\}$. For each $m\ge4$ (putting $N_m=2^m$), set
\[
 b_m(X)=\frac{w(X^2)}{w(X)^2}\in Y_{N_m},\qquad
 z_m(X)=b_m(X)\frac{r_4(X)}{r_8(X)}\in D_{N_m}^\times.
\]
Modulo $\lambda$, $b_m(t)=1$ for $t^4=1$; at order $8$, $w(t^2)=1$ and $w(t)^2=-1$ give $b_m(t)=-1$; at order $2^k$ ($k\ge4$), $b_m(t)=w(t)^{p_k-1}$ has odd order since $v_2(p_k-1)=k-1$ kills the $2$-part of $w(t)$. Meanwhile, $r_4(t)/r_8(t)\equiv -1\pmod\lambda$ precisely at primitive eighth roots and $1$ elsewhere. Therefore the multiplicative order $h_m$ of $z_m\bmod\lambda$ in $(S_{N_m}/3)^\times$ is odd, and compatibility of $w,r_4,r_8$ gives $h_m\mid h_{m+1}$.

Thus $u_m:=(1,z_m^{h_m})\in S_{3N_m}^\times$. Let $x_m\in A_{3N_m}\{2\}$ be $h_m^{-1}$ times the $2$-primary projection of the normalized class of $u_m$. Since $z_{m+1}$ reduces to $z_m$, we have $u_{m+1}|_{3N_m}=u_m^{h_{m+1}/h_m}$, so $x_{m+1}$ reduces to $x_m$ in $A_{3N_m}\{2\}$. Because $\tau(r_j)=r_j^{-1}$, we have $R(u_m)=b_m^{2h_m}=w(X^2)^{2h_m}w(X)^{-4h_m}$, and rescaling by $h_m^{-1}$ yields coordinates
\[
 \bar R(x_m) = (-4,2,0,\dots,0)\in\prod_{r=0}^{m-3}\Z/2^{m-r-1}\Z.
\]
Since $\psi_{2^r}$ commutes with $R$ (it permutes the twists $\omega,\omega^{-1}$), the shifted class $\psi_{2^r}(x_{a-r})\in A_{3N}\{2\}$ ($0\le r\le a-4$) has coordinates $c_r=-4$, $c_{r+1}=2$, and all other coordinates $0$. These are precisely the negatives of the basis vectors $y_r=1$ in \eqref{eq:param}.
\end{proof}

Combining Theorem~\ref{thm:P4} and Proposition~\ref{prop:P2} immediately proves the direct-sum isomorphism in Theorem~\ref{thm:dyadic}:
\[
 A_{3N}\{2\} = \bigoplus_{r=0}^{a-4}\langle \psi_{2^r}x_{a-r}\rangle
 \simeq \bigoplus_{r=0}^{a-4}\Z/2^{a-3-r}\Z.
\]

\section{General reciprocity obstructions on \texorpdfstring{$H^\times$}{H*}}\label{sec:recip}

We now prove Theorem~\ref{thm:recip} by a global reciprocity argument applying uniformly to all imaginary quadratic fields and all split primes $q_0$ (including $q_0=2$ and class number $h_E>1$).

\begin{proof}[Proof of Theorem~\ref{thm:recip}]
We begin with assertion (2). Let $M$ be any multiple of $q_0 m$. Changing a polynomial representative $P$ of $u\in S_M^\times$ by $(q^M-1)Q(q)$ changes $D_\eta(P)=\eta P'(\eta)/P(\eta)$ by $M Q(\eta)/P(\eta)\in M\OO_{q_0 m}$ at every $M$-th root $\eta$. Hence $\Delta_{f,m,q_0}$ descends to a homomorphism $S_M^\times\to\OO_E/M\OO_E$ (the value lies in $\OO_E$ because the sum is invariant under $\Gal(\Q(\zeta_{q_0 m})/E)$, as verified below). On any signed monomial $\pm q^k$, $D_\eta(\pm q^k)=k$ is constant in $\eta$, so the inner difference vanishes identically. For a generator $\psi_s(B_{a,b})$ of $Y_M$ (with $a,b$ coprime odd and prime to $M$), if $q_0\mid s$ then $(\zeta_{q_0}^j\zeta_m^b)^s=(\zeta_m^b)^s$ cancels each inner term. If $q_0\nmid s$, differentiating the block distribution identity $\prod_{j=0}^{q_0-1} B_{a,b}(\zeta_{q_0}^j q)=B_{a,b}(q^{q_0})$ \cite[(3.1)]{Dist} gives
\[
 \sum_{j=1}^{q_0-1} D_{\zeta_{q_0}^j \eta}(B_{a,b}(q^s))
 - (q_0-1)D_\eta(B_{a,b}(q^s))
 = q_0 s\bigl(D_{\eta^{q_0 s}}(B_{a,b})-D_{\eta^s}(B_{a,b})\bigr).
\]
Summing against $\chi(b)$ over $b\in(\Z/m\Z)^\times$ and substituting $b'=q_0 b$ (permitted since $q_0\nmid m$) multiplies the first sum by $\chi(q_0)^{-1}=1$, so the two sums cancel. This proves (2).

We now prove (1). Since $\Delta_{f,m,q_0}$ kills signed monomials, we may normalize $u\in V$. In particular $u(q)=u(q^{-1})$ by \cite[Lemma~2.3]{Dist}, so $u(\eta)$ is a real unit at every root of unity $\eta$.

Because $q_0$ splits in $E$, we have $(q_0)=\mf p_1\mf p_2$ in $\OO_E$ with $\mf p_1\ne\mf p_2$ and $\bar{\mf p}_1=\mf p_2$. Let $h_E$ be the class number of $E$ and write $\mf p_1^{h_E}=(\pi)$ with $\pi\in\OO_E$. Put $\alpha=\pi/\bar\pi\in E^\times$. Then $\alpha\bar\alpha=1$, the principal divisor of $\alpha$ is $h_E(\mf p_1-\mf p_2)\ne0$ (so $\alpha$ has infinite order in $E^\times$), and $\alpha$ is a local unit at every finite place of $E$ not dividing $q_0$.

By Dirichlet's theorem on primes in arithmetic progressions, there exist infinitely many rational primes $r\ge5$ such that $r\equiv1\pmod f$ and $r\nmid q_0 m$. Fix such a prime $r$. Since $\chi(r)=+1$, $r$ splits in $E$ into two conjugate primes $\mf r,\bar{\mf r}$, and the completion $E_{\mf r}$ is $\Q_r$. Because $\alpha\in\Z_r^\times$ has infinite order, its $r$-adic logarithm $\log_r(\alpha)$ is nonzero. Decomposing $\Z_r^\times=\mu_{r-1}\times(1+r\Z_r)$, we have $\mu_{r-1}\subset(\Z_r^\times)^{r^e}$ for all $e\ge0$, while $\log_r$ identifies $1+r\Z_r$ with $r\Z_r$. Setting $e=v_r(\log_r\alpha)-1\ge0$, there exists $A\in\Z_r^\times\setminus(\Q_r^\times)^r$ such that
\[
 \alpha = A^{r^e} \quad\text{in }\Q_r^\times.
\]
Put $n=e+1$ and $F_i=\Q_r(\zeta_{r^i})$ for $i\ge1$, with compatible $r$-power roots of unity.

Choose an integral polynomial $P\in\Z[q]$ representing $u\in V$ at Habiro level at least $2q_0 m r^n$. Then $P$ recovers all first jets of $u$ at orders dividing $q_0 m$ and all unit values of $u$ at orders dividing $q_0 m r^n$. Form the rational function
\[
 g(T) = \prod_{b\in(\Z/m\Z)^\times}
 \left(\frac{\prod_{j=1}^{q_0-1} P(\zeta_{q_0}^j\zeta_m^b T)}{P(\zeta_m^b T)^{q_0-1}}\right)^{\chi(b)}
 = \frac{N(T)}{M_0(T)},
\]
where $N(T)$ and $M_0(T)$ collect the positive and negative exponents separately. Every automorphism of $\Gal(\Q(\zeta_{q_0 m})/E)$ permutes $\{\zeta_{q_0}^j:1\le j\le q_0-1\}$ and maps $\zeta_m\mapsto\zeta_m^c$ with $\chi(c)=+1$, leaving both $N(T)$ and $M_0(T)$ fixed. Hence $N,M_0\in\OO_E[T]$, and complex conjugation of $E$ (which has $\chi(-1)=-1$) exchanges $N(T)$ and $M_0(T)$, so $\bar g(T)=g(T)^{-1}$. Moreover, since $u(q)=u(q^{-1})$ and $P$ agrees with $u$ at all $q_0 m$-th roots, pairing $b$ with $-b$ in $g(1)$ gives $g(1)=1$. Differentiating $\log g(T)$ at $T=1$ yields $g'(1)/g(1)=\Delta_{f,m,q_0}(u)\in\OO_E$, independently of $P$.

Put $x=g(\zeta_{r^n})\in E(\zeta_{r^n})^\times$. Both $N(\zeta_{r^n})$ and $M_0(\zeta_{r^n})$ are products of unit values of $u$ at roots of unity, so $x$ is a global unit in $E(\zeta_{r^n})$. Consider the global product formula \cite[Chapter~VI, Theorem~8.1]{Neu} for the $r^n$-th power norm residue symbol $(\alpha,x)_{r^n}$ over $E(\zeta_{r^n})$:
\begin{itemize}
\item At every archimedean place, $E(\zeta_{r^n})$ is totally complex, so the symbol is $1$.
\item At every finite place $v\nmid q_0 r$, both $\alpha$ and $x$ are units and $v\nmid r$, so the tame symbol is $1$.
\item At every place $v\mid q_0$, adjoining $\zeta_{q_0}$ and $\zeta_m$ shows that $\zeta_{q_0}^j\equiv1$ modulo the maximal ideal above $q_0$, whence $x\equiv1\pmod{\mf p_v}$. Since $r\ne q_0$ is odd, Hensel's lemma implies $x\in(E(\zeta_{r^n})_v^\times)^{r^n}$ (including when $q_0=2$), so $(\alpha,x)_{r^n,v}=1$.
\end{itemize}
Because $r\nmid f$, $E$ and $\Q(\zeta_{r^n})$ are linearly disjoint over $\Q$ and $r$ is totally ramified in $\Q(\zeta_{r^n})$, so there are precisely two places $w,\bar w$ of $E(\zeta_{r^n})$ above $r$, with completions $F_n$. Extending complex conjugation of $E$ by the identity on $\Q(\zeta_{r^n})$ exchanges $w$ and $\bar w$, inverts both $\alpha$ and $x$, and preserves the $r^n$-th roots of unity. Therefore
\[
 (\alpha,x)_{r^n,w} = (\alpha^{-1},x^{-1})_{r^n,\bar w} = (\alpha,x)_{r^n,\bar w}.
\]
The global product formula gives $(\alpha,x)_{r^n,w}^2=1$, and since $r$ is odd, $(\alpha,x)_{r^n,w}=1$. By power compatibility and the norm formula for the local Hilbert symbol \cite[Chapter~V, Proposition~3.2]{Neu} (note that $\beta^r=A\iff\beta^{r^n}=\alpha$),
\begin{equation}\label{eq:hilb-triv}
 1 = (\alpha,x)_{r^n,F_n} = (A,x)_{r,F_n} = (A,\Nm_{F_n/F_1}(x))_{r,F_1}.
\end{equation}

Let $\lambda_r=\zeta_r-1$, a uniformizer of $F_1=\Q_r(\zeta_r)$. We compute $\Nm_{F_n/F_1}(x)\bmod \lambda_r^2$. The minimal polynomial of $\zeta_{r^n}$ over $F_1$ is $T^{r^{n-1}}-\zeta_r$, so
\[
 \Nm_{F_n/F_1}(x) = \frac{\Res_T(T^{r^{n-1}}-\zeta_r,\,N(T))}{\Res_T(T^{r^{n-1}}-\zeta_r,\,M_0(T))}.
\]
Over a polynomial ring in characteristic $r$ with independent coefficients $c_i$, substituting $Z=W^{r^{n-1}}$ gives the universal identity
\[
 \Res_T\!\left(T^{r^{n-1}}-Z,\,\sum_i c_i T^i\right) = \sum_i c_i^{r^{n-1}} Z^i.
\]
Specializing into $\OO_{F_1}/r\OO_{F_1}$, where the coefficients of $N,M_0\in\OO_E[T]\subset\Z_r[T]$ reduce to $\F_r$ and satisfy $c_i^r=c_i$, yields $\Nm_{F_n/F_1}(x)\equiv g(\zeta_r)\pmod{r\OO_{F_1}}$. Since $r\ge5$, we have $v_{F_1}(r)=r-1\ge4$, so $r\in\lambda_r^2\OO_{F_1}$. Using $g(1)=1$ and $g'(1)=\Delta_{f,m,q_0}(u)$, Taylor expansion gives
\begin{equation}\label{eq:norm-cong}
 \Nm_{F_n/F_1}(x) \equiv 1 + \lambda_r\Delta_{f,m,q_0}(u) \pmod{\lambda_r^2\OO_{F_1}}.
\end{equation}

Finally, we determine the conductor of the local Kummer character $\psi_A:=(A,-)_{r,F_1}$ on the higher unit filtration $U_i=1+\lambda_r^i\OO_{F_1}$ of $F_1$. Removing a Teichm\"uller factor (which is an $r$-th power in $\Z_r^\times$), we may replace $A$ by $A_1=1+a_0 r$ with $a_0\in\Z_r^\times$. Because $[F_1:\Q_r]=r-1$ is prime to $r$, $A_1$ remains a non-$r$-th power in $F_1^\times$, so $L=F_1(\beta)$ with $\beta^r=A_1$ is a cyclic totally ramified extension of degree $r$. Put $y=\beta-1$; from $(1+y)^r=1+a_0 r$ we have $v_L(y)=v_{F_1}(r)=r-1$ while $v_L(\lambda_r)=r$, so $\pi_L=\lambda_r/y$ is a uniformizer of $L$. For the generator $\sigma\in\Gal(L/F_1)$ with $\sigma(\beta)=\zeta_r\beta$, we have $\sigma(y)-y=\lambda_r(1+y)$, and therefore
\[
 \frac{\sigma(\pi_L)}{\pi_L} - 1 = \frac{y}{\sigma(y)} - 1 = -\frac{\lambda_r(1+y)}{\sigma(y)}.
\]
Its $L$-valuation is $v_L(\lambda_r)-v_L(\sigma(y))=r-(r-1)=1$. Hence the unique ramification jump of $L/F_1$ is $t=1$. By local class field theory \cite[Chapter~XV, \S2, Corollary~2]{Ser}, the conductor of $\psi_A$ is $\mf p_{F_1}^{t+1}=\mf p_{F_1}^2$, meaning that $\psi_A$ vanishes on $U_2$ and is nontrivial on $U_1$. Since $|U_1/U_2|=r$, $\psi_A$ induces an isomorphism $U_1/U_2\xrightarrow{\sim}\mu_r$.

Combining \eqref{eq:hilb-triv} and \eqref{eq:norm-cong} forces $\Delta_{f,m,q_0}(u)\equiv0\pmod{\mf r}$. Since this holds for infinitely many primes $r\equiv1\pmod f$ and $\Delta_{f,m,q_0}(u)$ is a fixed algebraic integer in $\OO_E$, we conclude that $\Delta_{f,m,q_0}(u)=0$.
\end{proof}

\section{Global exclusion at \texorpdfstring{$3\cdot 2^a$}{3*2^a} and the restricted inverse limit}\label{sec:exclusion}

We apply Theorem~\ref{thm:recip} with $E=\Q(\sqrt{-2})$ ($f=8$, $q_0=3$) and $m=2^k$ ($k\ge3$). Let $\chi$ be the odd character modulo $8$ with $\chi(1)=\chi(3)=+1$ and $\chi(5)=\chi(7)=-1$, and put $\delta=\zeta_8+\zeta_8^3=i\sqrt2$ (with compatible $2$-power roots $\xi_k=\zeta_{2^k}$). Abbreviate $\Delta_k=\Delta_{8,2^k,3}$, and put
\[
 B_k(v) = \sum_{b\text{ odd}\bmod 2^k}\chi(b) D_{\xi_k^b}(v).
\]

\begin{proof}[Completion of the proof of Theorem~\ref{thm:dyadic}]
Fix $a\ge4$ and a unit $f\in H^\times$, normalized in $V$. Set $a'=2a-1$ and $N'=2^{a'}$. Let $u=\rho_{3N'}(f)\in U(3N')$. By Theorem~\ref{thm:P1}, $A_{N'}$ has odd order, so there exists an odd integer $M_0\ge1$ such that $R(u)^{M_0}\in Y_{N'}$. Write
\[
 R(u)^{M_0} = \prod_{r=0}^{a'-3} w(X^{2^r})^{P_r(\sigma)}
\]
with integral polynomials $P_r$, and set $c_r=P_r(3)\in\Z$. For every $k=j+3$ with $0\le j\le a-3$, differentiating the pullback reductions \eqref{eq:pullback} shows that
\[
 B_k\bigl(R(u)^{M_0}\bigr) \equiv M_0\,\Delta_k(f) = 0 \pmod{2^{a'}\OO_E},
\]
where the vanishing follows from Theorem~\ref{thm:recip}(1). On $S_{N'}$, the chain rule and $\chi(3)=+1$ imply that $\sigma$ acts on $B_k$ as multiplication by $3$.

To evaluate $B_k(w(X^{2^r}))\bmod 2^{a'}\OO_E$, put $c(t)=(t+1)/(2(t-1))$ in the fraction field. Since $t(1-t^s)'/(1-t^s)=s(c(t^s)+\tfrac12)$, the rational formula \eqref{eq:w-def} gives the exact identity
\[
 D_t(w) = 9c(t^9)-6c(t^3)+c(t)
\]
at every primitive $2^k$-th root $t$ ($k\ge3$). Notice that the fractions are combined algebraically before reducing modulo $2^{a'}$: clearing the denominator $1+X+X^2$ of \eqref{eq:w-def} yields an identity in $S_{N'}$ whose denominator evaluates to a unit at $t$, so this rational expression agrees with the group-ring derivative modulo $2^{a'}\OO_E$. Summing against $\chi(b)$ and using $\chi(3)=+1$ gives
\[
 B_k(w) \equiv (9-6+1)\sum_{b\text{ odd}\bmod 2^k}\chi(b)c(\xi_k^b)
 = 4\sum_{b\text{ odd}\bmod 2^k}\chi(b)c(\xi_k^b) \pmod{2^{a'}\OO_E}.
\]
For any root $t\ne1$ and $d\ge1$, logarithmic differentiation of $X^d-t=\prod_{z^d=t}(X-z)$ at $X=1$ gives $\sum_{z^d=t} c(z)=d\,c(t)$. Applying this with $d=2^{k-3}$ along the fibers of $\xi_k^b\mapsto (\xi_k^b)^d=\xi_3^{b\bmod 8}$ (on which $\chi(b)$ is constant) and using $c(\xi_3)+c(\xi_3^3)=-\delta$ yields
\[
 B_k(w) \equiv 4\cdot 2^{k-3}\cdot 2(c(\xi_3)+c(\xi_3^3)) = -2^k\delta \pmod{2^{a'}\OO_E}.
\]
For a shifted generator $w(X^{2^r})$ with $0\le r\le j=k-3$, the chain rule supplies a factor $2^r$, and as $b$ runs over odd residues modulo $2^k$, $(\xi_k^b)^{2^r}=\xi_{k-r}^b$ hits each odd residue modulo $2^{k-r}$ with multiplicity $2^r$ and constant $\chi(b)$. Hence
\[
 B_{j+3}\bigl(w(X^{2^r})\bigr) \equiv 2^r\cdot 2^r\,B_{j+3-r}(w)
 = -2^{j+r+3}\delta \pmod{2^{a'}\OO_E} \qquad (0\le r\le j).
\]
For $r>j$, we have $(\xi_k^b)^{2^r}=(\xi_k^{b+4})^{2^r}$ while $\chi(b+4)=-\chi(b)$, so $B_{j+3}(w(X^{2^r}))\equiv0\pmod{2^{a'}\OO_E}$. Combining all factors gives
\[
 -\delta\sum_{r=0}^j 2^{j+r+3} c_r \equiv 0 \pmod{2^{a'}\OO_E}
 \qquad (0\le j\le a-3).
\]
Since $\delta^2=-2$, the ring $\OO_E=\Z[\delta]$ has $\delta$-adic valuation $1$ on $\delta$ and $2$ on $2$, so $\delta\mid 2^m$ in $\OO_E$ implies $2^m$ divides the integer coefficient itself. Hence
\[
 \sum_{r=0}^j 2^{j+r+3} c_r \equiv 0 \pmod{2^{a'}} \qquad (0\le j\le a-3).
\]
Induction on $j$ yields $2^{a'-2j-3}\mid c_j$ for every $0\le j\le a-3$: indeed, for $r<j$ the induction hypothesis gives $v_2(2^{j+r+3}c_r)\ge (j+r+3)+(a'-2r-3)=a'+j-r>a'$, so only the $r=j$ term survives modulo $2^{a'}$. Because $a'=2a-1$, we have
\[
 a'-2j-3 = 2a-2j-4 \ge a-j-1 \qquad (0\le j\le a-3).
\]
Reducing $R(u)^{M_0}$ from level $N'=2^{a'}$ to level $N=2^a$ preserves the first $a-2$ coordinates $c_0,\dots,c_{a-3}$ and sends all factors $r>a-3$ into $W(C_4)=1$. Since $M_0$ is odd, $\bar R(\rho_{3N}(f))\{2\}=0$ in \eqref{eq:Qa-coords}. By Theorem~\ref{thm:P4}, the $2$-primary projection of $\rho_{3N}(f)$ in $A_{3N}$ is zero.

It remains to compute the restricted inverse limit and its surjection from $\Lcyc/\im(H^\times)$. Under reduction $A_{3\cdot 2^{a+1}}\{2\}\to A_{3\cdot 2^a}\{2\}$, compatibility of the classes $x_m$ implies that $\psi_{2^r}(x_{a+1-r})$ maps to $\psi_{2^r}(x_{a-r})$ for $0\le r\le a-4$. For the final generator $r=a-3$, namely $\psi_{2^{a-3}}(x_4)$, its $\bar R$-coordinates at level $3\cdot 2^{a+1}$ are $c_{a-3}=-4\bmod 8$ and $c_{a-2}=2\bmod 4$, with all other coordinates $0$. Upon reducing to level $3\cdot 2^a$, slot $a-3$ reduces modulo $4$ (killing $-4$) and slot $a-2$ disappears (as $W(C_4)=1$), so $\bar R(\psi_{2^{a-3}}(x_4)|_{3\cdot 2^a})=0$, and hence $\psi_{2^{a-3}}(x_4)$ maps to $0$ by Theorem~\ref{thm:P4}. Thus the transition maps are coordinatewise projection dropping the last summand, giving
\[
 \varprojlim_{a\ge4} A_{3\cdot 2^a}\{2\} \simeq \prod_{r\ge0}\Z_2.
\]

Finally, to show that $\Lcyc\to\prod_{r\ge0}\Z_2$ is surjective, fix any compatible sequence $(z_a)_{a\ge4}$ with $z_a\in A_{3\cdot 2^a}\{2\}$. For each finite set of cyclic orders $\mathcal S$, choose a common multiple $M$ of $\mathcal S$ and of $3\cdot 2^{a_0}$ (where $a_0$ exceeds all $2$-adic valuations appearing in $\mathcal S$). Write $M=3\cdot 2^a\cdot M_{\mathrm{odd}}$ with $a\ge a_0$ and $\gcd(M_{\mathrm{odd}},6)=1$. Starting from $z_a\in A_{3\cdot 2^a}\{2\}$, lift $z_a$ prime by prime across the prime divisors of $M_{\mathrm{odd}}$ using the transfer homomorphism $E_p$ of \cite[Lemma~9.1]{Dist} (for $p\nmid 6$, $E_p$ multiplies by a power of $p$, which is odd and therefore invertible on $2$-primary groups, so $E_p(y^{c})$ with $c p^{v_p(D)}\equiv1\bmod 2^{a-3}$ lifts $y$ identically). Restricting this lift in $A_M\{2\}$ to all orders in $\mathcal S$ solves every finite subsystem of compatibility equations in $\prod_N A_N$. By compactness of the product of finite groups, $(z_a)_{a\ge4}$ lifts to $\Lcyc$. Since $\im(H^\times)$ projects trivially to $\varprojlim_{a\ge4} A_{3\cdot 2^a}\{2\}$, the surjection factors through $\Lcyc/\im(H^\times)$.
\end{proof}

\section{Obstructed \texorpdfstring{$p$}{p}-adic towers at \texorpdfstring{$7\cdot 3^a$}{7*3^a} and \texorpdfstring{$5\cdot 2^a$}{5*2^a}}\label{sec:towers}

We now apply Theorem~\ref{thm:recip} to two further split pairs $(E,q_0)$ to prove Theorem~\ref{thm:towers}. For any odd prime $q_0$ and any $N$ coprime to $q_0$, the rational function
\begin{equation}\label{eq:wq0}
 w_{q_0}(X) = X^{-(q_0-1)^2/2}\frac{(1-X)(1-X^{q_0^2})}{(1-X^{q_0})^2}
            = X^{-(q_0-1)^2/2}\frac{[q_0]_{X^{q_0}}}{[q_0]_X}
\end{equation}
represents the Hoechsmann block $B_{q_0,\,q_0+kN}(X)\in W(C_N)$ at every $N$-th root of unity (choosing $k\in\{1,2\}$ so that $q_0+kN$ is odd; it is automatically coprime to $q_0$ and $N$). In particular $w_{q_0}$ is compatible across all levels $N=p^a$. Using $t(1-t^s)'/(1-t^s)=s(c(t^s)+\tfrac12)$ with $c(t)=(t+1)/(2(t-1))$, the constant terms cancel identically and we obtain at every $N$-th root $t\ne1$:
\begin{equation}\label{eq:Dwq0}
 D_t(w_{q_0}) = q_0^2 c(t^{q_0^2}) - 2q_0 c(t^{q_0}) + c(t).
\end{equation}
Consequently, for any odd quadratic character $\chi$ of conductor $f\mid N$ with $\chi(q_0)=+1$, setting $B_f(v)=\sum_{b\in(\Z/f\Z)^\times}\chi(b)D_{\zeta_f^b}(v)$ gives
\begin{equation}\label{eq:Bfwq0}
 B_f(w_{q_0}) \equiv (q_0-1)^2 \sum_{b\in(\Z/f\Z)^\times}\chi(b)c(\zeta_f^b) \pmod{N\OO_E}.
\end{equation}

For any $N$ coprime to $q_0$, the Cartesian square
\[
 S_{q_0 N} \xrightarrow{\;\sim\;} S_N \times_{S_N/q_0} S_N[\zeta_{q_0}],
 \qquad q\longmapsto (X,\zeta_{q_0} X),
\]
carries the norm-ratio homomorphism
\[
 R_{q_0}: S_{q_0 N}^\times \longrightarrow S_N^\times,\qquad
 R_{q_0}(B,C) = \frac{\Nm_{S_N[\zeta_{q_0}]/S_N}(C)}{B^{q_0-1}},
\]
which sends $Y_{q_0 N}$ into $(\sigma_{q_0}-q_0)Y_N$ (where $\sigma_{q_0}(X)=X^{q_0}$) by the block distribution identity, and satisfies
\begin{equation}\label{eq:Delta-R}
 \Delta_{f,f,q_0}(u) \equiv B_f\bigl(R_{q_0}(u)\bigr) \pmod{N\OO_E}
 \qquad (u\in S_{q_0 N}^\times,\ f\mid N).
\end{equation}
Moreover, if $t\in Y_N$ satisfies $t\equiv1\pmod{q_0}$ in $S_N/q_0$, then $u=(1,t)\in S_{q_0 N}^\times$ is symmetric ($u(q^{-1})=u(q)$, since $t(X^{-1})=t(X)$ has integral coefficients) and lies in $U(q_0 N)$ automatically: indeed $u(1)=1$, symmetry gives $2u'(1)\equiv0\pmod{q_0 N}$ (hence $q_0\mid u'(1)$ as $q_0$ is odd), and $u\equiv1\pmod{q^N-1}$ gives $N\mid u'(1)$, so $q_0 N\mid u'(1)$.

\subsection{The \texorpdfstring{$3$}{3}-adic tower at \texorpdfstring{$7\cdot 3^a$}{7*3^a}}\label{subsec:7-3a}
Take $E=\Q(\sqrt{-3})$ ($f=3$, $\chi(1)=+1$, $\chi(2)=-1$, $\delta_3=\omega-\omega^{-1}=i\sqrt3$) and $q_0=7$, which splits in $E$ since $\chi(7)=+1$. Fix $a\ge2$ and put $N=3^a$. Because $v_3(7-1)=1$, the class $[7]$ generates $G_N=(\Z/N\Z)^\times/\{\pm1\}$ of order $s=3^{a-1}$, and $w_7(X)$ represents the generator $([7]-1)^2$ of $W(C_N)\simeq\Z[X]/(\nu_s(X))$. Quotienting by $\sigma_7-7$ maps $W(C_N)$ onto $\Z/\nu_s(7)\Z$, where $\nu_s(7)=(7^s-1)/6$ has $3$-adic valuation $v_3(\nu_s(7))=a-1$.

Define
\[
 b_a(X) = \frac{w_7(X^3)}{w_7(X)^3} \in Y_N.
\]
We claim that the multiplicative order $h_a$ of $b_a\bmod 7$ in $(S_N/7)^\times$ is prime to $3$. In characteristic $7$, for every $N$-th root $t\ne1$, \eqref{eq:wq0} reduces to $w_7(t)=(t+t^{-1}-2)^{18}$. At order $3$ ($t^2+t+1=0$), $t+t^{-1}-2=-3\equiv4\pmod 7$, so $w_7(t)=4^{18}=(4^3)^6\equiv1\pmod 7$. At exact order $3^k$ ($2\le k\le a$), put $r_k=7^{3^{k-2}}$. Since $v_3(r_k-1)=k-1$, $t^{r_k}=\zeta t$ for a primitive cube root $\zeta$, and $t^{r_k^2}=\zeta^2 t$. By the block distribution identity at $3$ and $7$-Frobenius in $\F_7(t)$,
\[
 w_7(t^3)=w_7(t)w_7(\zeta t)w_7(\zeta^2 t)=w_7(t)^{1+r_k+r_k^2},
\]
so $b_a(t)=w_7(t)^{r_k^2+r_k-2}=w_7(t)^{(r_k-1)(r_k+2)}$. Because $v_3(r_k-1)=k-1$ and $v_3(r_k+2)\ge1$, we have
\[
 v_3\bigl((r_k-1)(r_k+2)\bigr) \ge k = v_3(7^{3^{k-1}}-1) = v_3\bigl(|\F_7(t)^\times|\bigr).
\]
Hence the order of $b_a(t)$ in $\F_7(t)^\times$ is prime to $3$ for every $k\ge2$, proving $3\nmid h_a$ and $h_a\mid h_{a+1}$.

Put $u_a=(1,b_a^{h_a})\in U(7N)$, and let $x_a^{(3)}\in A_{7N}\{3\}$ be $h_a^{-1}$ times the $3$-primary projection of $[u_a]$. Compatibility of $w_7$ gives $x_{a+1}^{(3)}|_{7N}=x_a^{(3)}$. Under $R_7$, we have $R_7(u_a)=b_a^{6h_a}=w_7(X^3)^{6h_a}w_7(X)^{-18h_a}$. Because $W(C_N)$ is a direct factor of $Y_N$, the top coordinate of $R_7(u_a)$ in $W(C_N)/(\sigma_7-7)W(C_N)\simeq\Z/\nu_s(7)\Z$ is $-18h_a$. As $v_3(-18h_a)=2$ and $v_3(\nu_s(7))=a-1$, it follows that
\[
 \ord\bigl(x_a^{(3)}\bigr) \ge 3^{a-3} \qquad (a\ge4).
\]
Lifting along primes $\ell\ne3$ via the transfer of \cite[Lemma~9.1]{Dist} (whose multipliers are prime to $3$ and hence invertible on finite $3$-groups) and applying compactness yields a compatible element $y^{(3)}\in\Lcyc$ projecting to $x_a^{(3)}$ at every level $7\cdot 3^a$. The unbounded orders give a faithful continuous homomorphism $\Z_3\hookrightarrow \Lcyc$, $\alpha\mapsto\alpha y^{(3)}$, with closed image by compactness.

To obstruct every nonzero $\alpha y^{(3)}$ from $\im(H^\times)$, note that $B_3$ annihilates $w_7(X^3)$ (since $D_\omega(f(X^3))-D_{\omega^{-1}}(f(X^3))=3D_1(f)-3D_1(f)=0$) and that $c(\omega)-c(\omega^{-1})=2c(\omega)=-\tfrac13\delta_3$. By \eqref{eq:Bfwq0},
\[
 B_3(w_7) \equiv (7-1)^2\bigl(-\tfrac13\delta_3\bigr) = -12\delta_3 \pmod{3^a\OO_E}.
\]
Using \eqref{eq:Delta-R} and rescaling by $h_a^{-1}$ (which is invertible in $\Z_3$) gives
\[
 \Delta_{3,3,7}\bigl(x_a^{(3)}\bigr)
 \equiv B_3(b_a^6) = -18\,B_3(w_7) \equiv 216\,\delta_3 \pmod{3^a\OO_E}.
\]
Since $v_3(216)=3$, for every $a\ge4$ (starting at $M=7\cdot 81=567$, where $216\delta_3\equiv 54\delta_3\not\equiv0\pmod{81\OO_E}$) this value is nonzero. If $\alpha y^{(3)}$ ($0\ne\alpha\in\Z_3$) were represented by $f\in H^\times$, then Theorem~\ref{thm:recip}(1) would force $216\alpha\delta_3\equiv0\pmod{3^a\OO_E}$ for all $a\ge4$, contradicting $\alpha\ne0$ in the torsion-free lattice $\OO_E\otimes\Z_3$. This proves Theorem~\ref{thm:towers}(1).

\subsection{The \texorpdfstring{$2$}{2}-adic tower at \texorpdfstring{$5\cdot 2^a$}{5*2^a}}\label{subsec:5-2a}
Take $E=\Q(i)$ ($f=4$, $\chi(1)=+1$, $\chi(3)=-1$, $\OO_E=\Z[i]$) and $q_0=5$, which splits in $E$ since $\chi(5)=+1$. Fix $a\ge3$ and put $N=2^a$. Here $[5]$ generates $G_N$ of order $s=2^{a-2}$, $w_5(X)$ generates $W(C_N)$, and $\nu_s(5)=(5^s-1)/4$ has $2$-adic valuation $v_2(\nu_s(5))=a-2$.

Set $b_a(X)=w_5(X^2)/w_5(X)^2\in Y_N$. In characteristic $5$, for $t^N=1$, $t\ne1$, \eqref{eq:wq0} reduces to $w_5(t)=(t+t^{-1}-2)^8$, which equals $1$ at orders $2$ and $4$. At exact order $2^k$ ($3\le k\le a$), put $r_k=5^{2^{k-3}}$; then $v_2(r_k-1)=k-1$, so $t^{r_k}=-t$ and $w_5(t^2)=w_5(t)w_5(-t)=w_5(t)^{1+r_k}$. Thus
\[
 b_a(t) = w_5(t)^{r_k-1} = (t+t^{-1}-2)^{8(r_k-1)}.
\]
Since $v_2(8(r_k-1))=k+2>k=v_2(5^{2^{k-2}}-1)=v_2(|\F_5(t)^\times|)$, the order $h_a$ of $b_a\bmod 5$ in $(S_N/5)^\times$ is odd, with $h_a\mid h_{a+1}$.

Put $u_a=(1,b_a^{h_a})\in U(5N)$ and define $x_a^{(2)}\in A_{5N}\{2\}$ as $h_a^{-1}$ times the $2$-primary projection of $[u_a]$. Then $R_5(u_a)=b_a^{4h_a}=w_5(X^2)^{4h_a}w_5(X)^{-8h_a}$ has top coordinate $-8h_a$ in $W(C_N)/(\sigma_5-5)W(C_N)\simeq\Z/\nu_s(5)\Z$. Since $v_2(-8h_a)=3$ and $v_2(\nu_s(5))=a-2$, we obtain
\[
 \ord\bigl(x_a^{(2)}\bigr) \ge 2^{a-5} \qquad (a\ge6,\ M\ge320).
\]
Transferring along odd primes and taking a limit by compactness produces a closed embedding $\Z_2\hookrightarrow \Lcyc$, $\alpha\mapsto\alpha y^{(2)}$. Now $B_4$ kills $w_5(X^2)$ (as $D_i(f(X^2))-D_{-i}(f(X^2))=2D_{-1}(f)-2D_{-1}(f)=0$) and $c(i)-c(-i)=2c(i)=-i$, so \eqref{eq:Bfwq0} gives $B_4(w_5)\equiv (5-1)^2(-i)=-16i\pmod{2^a\Z[i]}$. By \eqref{eq:Delta-R},
\[
 \Delta_{4,4,5}\bigl(x_a^{(2)}\bigr)
 \equiv B_4(b_a^4) = -8\,B_4(w_5) \equiv 128\,i \pmod{2^a\Z[i]}.
\]
For every $a\ge8$ ($M\ge1280$) this is nonzero modulo $2^a\Z[i]$. Applying Theorem~\ref{thm:recip}(1) as above excludes every nonzero $\alpha y^{(2)}$ ($\alpha\in\Z_2$) from $\im(H^\times)$, completing the proof of Theorem~\ref{thm:towers}.

\begin{remark}[Scope and open questions]\label{rem:scope}
Theorem~\ref{thm:dyadic} determines the complete $2$-primary group $A_{3\cdot 2^a}\{2\}$ and excludes all of it from $\im(H^\times)$. Whether the odd part of $A_{3\cdot 2^a}$ vanishes for all $a\ge4$ (and hence whether $\rho_{3\cdot 2^a}(V)=Y_{3\cdot 2^a}$ integrally for all $a$) depends on the odd parts of $h_{2^a}^+$ and $h_{3\cdot 2^a}^+$ as well as on the order of $w\bmod 3$ in $\F_{3^{2^{a-2}}}^\times$, and remains open in general. Similarly, Theorem~\ref{thm:towers} constructs obstructed $p$-adic towers in $A_{7\cdot 3^a}\{3\}$ and $A_{5\cdot 2^a}\{2\}$ without classifying the full primary quotients at those orders. Note also that $\Delta_{4,4,5}$ vanishes modulo $8\Z[i]$ and $16\Z[i]$ on $W(C_8)$ and $W(C_{16})$, so it does not obstruct the sporadic class of order $2$ in $A_{40}$ directly at level $40$.
\end{remark}

\end{document}